\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{xcolor}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem,microtype}
\usepackage[colorlinks,allcolors=black,urlcolor=blue!70!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem*{question}{Open questions}
\newcommand{\cc}[1]{\binom{#1}{2}}
\newcommand{\by}{\times}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Tr}{\operatorname{Tr}}
\title{Three disjoint projective planes\\ and the box problem on thin blocks}
\author{Robert Foster}
\date{31 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Let $F(a,b,c)$ be the largest number of cells of an $a\by b\by c$ block that can be filled so that no $2\by2\by2$ box, whose coordinates need not be consecutive, has all eight corners filled. We prove that $F(3,n,n)=n^2+3n(q+1)$ for every prime power $q\ge3$, where $n=q^2+q+1$. Equivalently, three projective planes of order $q$ can be placed on the same points and lines so that no point--line pair is incident in two of them. The formula is false for $q=2$. Except for a few small $q$, the three planes come from a Singer difference set $D$ and two of its images $tD+s$ and $r-D$, and a counting argument shows that $s$ and $r$ can be chosen so that the three sets are disjoint. For any number $a$ of layers we show that $F(a,q^2+q+1,q^2+q)$ reaches the simple upper bound if and only if $\cc a\le q$. In that case we also determine $F(a,n,n)$ up to $\cc a(q+1)$. We give exact examples with four and five layers. All theorems are formally verified in Lean~4.
\end{abstract}

\section{Introduction}

Take a block of $a\by b\by c$ cells and fill some of them. A \emph{box} is given by two different values of each of the three coordinates; its corners are the eight resulting cells. The two values need not be neighbors. A filled set is \emph{box-free} if no box has all eight corners filled. Let $F(a,b,c)$ be the largest size of a box-free set. We think of $a$ as the number of \emph{layers}; each layer is a $b\by c$ table, and a \emph{place} is a cell of this table.

In other words, $F(a,b,c)$ is the largest number of edges of a $3$-partite $3$-uniform hypergraph with parts of sizes $a,b,c$ that does not contain $K^{(3)}_{2,2,2}$. This is the three-dimensional version of Zarankiewicz's problem~\cite{Zar}, and it goes back to Erd\H{o}s~\cite{Erd}. Most work on it is about the order of magnitude. Here we ask for exact values.

A set of places in a table is \emph{rectangle-free} if no two rows and two columns have all four crossings in the set. Let $z(b,c)$ be the largest size of such a set. Counting the filled layers at each place gives the bound of Mulrenin and Nagle~\cite{MN},
\begin{equation}\label{basic}
F(a,b,c)\le bc+\cc a\,z(b,c).
\end{equation}
In~\cite{F1} we showed that equality holds if and only if the $b\by c$ table contains $\cc a$ pairwise disjoint rectangle-free sets with $z(b,c)$ places each. So the box problem on thin blocks becomes a question about packing extremal tables. In~\cite{F1} we used translates of an affine plane, which gives the exact value of $F(a,q^2,q^2+q)$ for $\cc a\le q$, and we asked for which other tables such a packing exists. This paper answers the question for projective planes and three layers.

Throughout, $q$ is a prime power and $n=q^2+q+1$. By a theorem of Reiman~\cite{Rei}, $z(n,n)=n(q+1)$, and the rectangle-free sets of this size are the incidence tables of the projective planes of order $q$.

\begin{theorem}[three layers]\label{main}
For every prime power $q\ge3$, with $n=q^2+q+1$,
\[F(3,n,n)=n^2+3n(q+1).\]
For $q=2$ this is false: $F(3,7,7)<112$.
\end{theorem}

In the language of planes, Theorem~\ref{main} says the following.

\begin{corollary}\label{planes}
For every prime power $q\ge3$ there are three projective planes of order $q$ on the same set of points and the same set of lines, such that no point--line pair is incident in more than one of them.
\end{corollary}

\begin{theorem}[any number of layers]\label{many}
Let $a\ge1$ and let $q$ be a prime power. Then
\[F(a,\,q^2+q+1,\,q^2+q)=(q^2+q+1)(q^2+q)+\cc a(q^2+q)(q+1)\]
if and only if $\cc a\le q$.
\end{theorem}

So for a fixed number of layers the formula of Theorem~\ref{many} holds for all but finitely many prime powers.

\begin{theorem}[square layers]\label{square}
Let $a\ge1$, let $q$ be a prime power with $\cc a\le q$, and $n=q^2+q+1$. Then
\[n^2+\cc a(n-1)(q+1)\ \le\ F(a,n,n)\ \le\ n^2+\cc a\,n(q+1).\]
The two sides differ by $\cc a(q+1)$ only. The right side is attained for $a=4$ and $q=7,8,9,11,13$, and for $a=5$ and $q=13$.
\end{theorem}

\subsection*{Related work}
A table that is cut completely into incidence matrices of designs is called a \emph{mosaic} by Gnilke, Greferath and Pav\v{c}evi\'c~\cite{GGP}. They have mosaics of $q$ affine planes for every $q$, and of any resolvable design. Projective planes are not resolvable, and much less is known for them. \'Custi\'c, Kr\v{c}adinac and Zhou~\cite{CKZ} study tilings of groups by disjoint difference sets, with complete tilings for the planes of order $2,5,7,8$, and $14$ disjoint sets for order $17$. Kr\v{c}adinac~\cite{Kr} found a mosaic with three planes of order $3$, which cannot come from difference sets. So Corollary~\ref{planes} was known for some single orders. We have not found it for all prime powers. Wang, Fan and Sagar~\cite{WFS} study pairs of Singer sets with few common members. It is well known that $-D$ meets every translate of $D$ in at most two points, see Jungnickel and Vedder~\cite{JV}. For odd $q$ the same holds for $2D$, see Baker, Brown, Ebert and Fisher~\cite{BBEF}. Lemma~\ref{few} is a weaker bound of this kind for other multiples.

Theorem~\ref{many} is a small step from the affine case in~\cite{F1}. Its tables extend those of K.~Berg, published by Fenner, Gasarch, Glover and Purewal~\cite{FGGP}, by $q+1$ rows. A related question asks for colorings of all cells of a grid without a box in one color; see Cooper, Fenner and Purewal~\cite{CFP}.

\subsection*{How the proof of Theorem~\ref{main} works}
A Singer difference set $D$ modulo $n$ gives one plane. Multiplying by a number $t$ coprime to $n$ and adding a constant gives further planes, and two such planes are disjoint exactly if the two sets are. We take $D$, $tD+s$ and $r-D$ with $t=2$ or $t=5$. The set $D$ and a translate of $tD$ have at most a few common members, because the common members are roots of a polynomial of small degree (Lemma~\ref{few}). As the average number of common members is slightly more than one, many translates must then miss $D$ completely (Lemma~\ref{empty}). This leaves many choices for $s$ and for $u=r-s$, and one more condition on the sum $s+u$. A second moment count shows that some choice satisfies it (Lemma~\ref{notsum}). The count works for odd $q\ge9$ and even $q\ge32$; the other orders are settled by examples.

\section{The general rule}\label{rule}

\begin{lemma}\label{bound}
Let $M$ be such that every rectangle-free set of places in a $b\by c$ table has at most $M$ places. Then $F(a,b,c)\le bc+\cc aM$.
\end{lemma}
\begin{proof}
Let $S$ be box-free, and let $h(p)$ be the number of layers that are filled at the place $p$. For every whole number $h\ge0$ we have $h\le1+\cc h$. For two layers, the places filled in both form a rectangle-free set, because a rectangle there would give a box. So $\sum_p\cc{h(p)}$, which counts these common places over all pairs of layers, is at most $\cc aM$. Hence $|S|=\sum_ph(p)\le bc+\cc aM$.
\end{proof}

\begin{lemma}\label{tables}
Suppose that a $b\by c$ table has $\cc a$ pairwise disjoint rectangle-free sets with $m$ places each. Then there is a box-free set of $bc+\cc am$ cells in the $a\by b\by c$ block.
\end{lemma}
\begin{proof}
Give each pair $i<j$ of layers one of the sets, $T_{ij}$. At a place of $T_{ij}$ fill the layers $i$ and $j$. At all other places fill only layer $0$. This gives $bc+\cc am$ cells. Two layers $i<j$ are both filled only at the places of $T_{ij}$, so a box would give a rectangle in $T_{ij}$.
\end{proof}

\begin{lemma}\label{room}
If the bound in Lemma~\ref{bound} is attained, then $\cc aM\le bc$, and the common places of the $\cc a$ pairs of layers are pairwise disjoint rectangle-free sets with $M$ places each.
\end{lemma}
\begin{proof}
All inequalities in the proof of Lemma~\ref{bound} are now equalities. So $h(p)=1+\cc{h(p)}$ for every $p$, which means that $h(p)$ is $1$ or $2$, and each pair of layers has exactly $M$ common places. A place with $h(p)=2$ belongs to one pair only. The number of these places is $\cc aM$, and it is at most $bc$.
\end{proof}

\begin{lemma}[the first bound is due to Reiman~\cite{Rei}; the counting goes back to~\cite{KST}]\label{flat}
Let $q\ge1$ and $n=q^2+q+1$. A rectangle-free set has at most $n(q+1)$ places in an $n\by n$ table, and at most $(q^2+q)(q+1)$ places in an $n\by(q^2+q)$ table.
\end{lemma}
\begin{proof}
Let the table have $c$ columns, and let $r_x$ be the number of places of the set $P$ in row $x$. Two columns are together in at most one row, so $\sum_x\cc{r_x}\le\cc c$. For every whole number $r$ we have $(r-q)(r-q-1)\ge0$, that is, $2\cc r\ge2qr-q(q+1)$. Adding over the $n$ rows gives $2q|P|\le c(c-1)+nq(q+1)$. For $c=n$ the right side is $2nq(q+1)$. For $c=q^2+q$ it is $q(q+1)(q^2+q-1+n)=2q(q+1)(q^2+q)$. Divide by $2q$.
\end{proof}

\section{Any number of layers}\label{strips}

\begin{lemma}\label{strip}
For a prime power $q$, the $(q^2+q+1)\by(q^2+q)$ table has $q$ pairwise disjoint rectangle-free sets with $(q^2+q)(q+1)$ places each.
\end{lemma}
\begin{proof}
Let $K$ be the field with $q$ elements and $K'=K\cup\{\infty\}$ the set of \emph{directions}. Take as rows the $q^2$ points $(x,y)$ of $K^2$ and the $q+1$ directions, and as columns the pairs $(d,b)$ with $d\in K'$ and $b\in K$. For each $k\in K$ choose a permutation $\pi_k$ of $K'$ such that $\pi_k(r)\ne\pi_l(r)$ for all $r$ when $k\ne l$; for example, number the directions by $0,\dots,q$ and let the $\pi_k$ be addition of $q$ different constants modulo $q+1$. The set $T_k$ has these places:
\begin{itemize}[nosep]
\item row $(x,y)$ and column $(d,b)$ with $d\in K$, if $y=dx+b+k$;
\item row $(x,y)$ and column $(\infty,b)$, if $x=b+k$;
\item row $r\in K'$ and column $(d,b)$, if $d=\pi_k(r)$.
\end{itemize}

\emph{Disjoint.} In the first two cases the row and the column determine $k$. In the third case this is the choice of the permutations.

\emph{Rectangle-free.} For a fixed $k$ the column $(d,b)$ holds the points of a line with direction $d$, and different columns belong to different lines. Two different points lie on only one line, so two rows that are points have at most one common column. All columns of a row $r\in K'$ have the same direction $\pi_k(r)$. Their lines are parallel, so a point is on only one of them. Two rows $r\ne r'$ in $K'$ have no common column, because $\pi_k(r)\ne\pi_k(r')$.

\emph{Size.} Each of the $q^2+q$ columns has the $q$ points of its line and one row $r\in K'$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{many}]
Let $\cc a\le q$. By Lemma~\ref{strip} there are $\cc a$ disjoint rectangle-free sets with $(q^2+q)(q+1)$ places. Lemma~\ref{tables} gives a block with the claimed number of cells, and by Lemmas~\ref{bound} and~\ref{flat} no box-free set has more.

Conversely, let the formula hold. By Lemma~\ref{room}, $\cc a(q^2+q)(q+1)\le(q^2+q+1)(q^2+q)$. So $\cc a(q+1)\le q^2+q+1<(q+1)^2$, and $\cc a\le q$.
\end{proof}

\begin{proof}[Proof of the bounds in Theorem~\ref{square}]
Add an empty column to the tables of Lemma~\ref{strip}. This gives $\cc a$ disjoint rectangle-free sets with $(n-1)(q+1)$ places in the $n\by n$ table, and Lemma~\ref{tables} gives the lower bound. The upper bound follows from Lemmas~\ref{bound} and~\ref{flat}. The examples for $a=4$ and $a=5$ are in the appendix.
\end{proof}

\section{Three layers: sets of numbers modulo $n$}

Call $D\subset\Z_n$ a \emph{difference set} here if it has $q+1$ members and every nonzero number modulo $n$ is a difference of two members in exactly one way. Since $n-1=q(q+1)$, it is enough that no nonzero difference occurs twice. For such a $D$ the table $\{(y,z):z-y\in D\}$ is rectangle-free: if the rows $y_1\neq y_2$ have the columns $z_1\ne z_2$ in common, then $z_1-y_1$, $z_1-y_2$, $z_2-y_1$, $z_2-y_2$ are in $D$, and the difference $y_2-y_1$ occurs twice. The table has $n(q+1)$ places. Disjoint sets give disjoint tables. So by Lemmas~\ref{bound}, \ref{tables} and~\ref{flat}, Theorem~\ref{main} holds for $q$ as soon as we find three pairwise disjoint difference sets.

If $D$ is a difference set and $t$ is coprime to $n$, then $tD+s$ is a difference set for every $s$. We look for the three sets
\[D,\qquad tD+s,\qquad r-D,\]
where $t=2$ if $q$ is odd and $t=5$ if $q$ is a power of $2$. This $t$ is coprime to $n$: $n$ is odd, and $2^{2k}+2^k+1$ is $1$, $2$ or $3$ modulo $5$.

\begin{lemma}[Singer~\cite{Sin}]\label{singer}
Let $K\subset L$ be fields with $q$ and $q^3$ elements, $g$ a generator of $L^*$, and $\Tr$ the trace from $L$ to $K$. Then $D=\{k\in\Z_n:\Tr(g^k)=0\}$ is well defined and is a difference set.
\end{lemma}
\begin{proof}
Since $q^3-1=n(q-1)$, the power $g^n$ generates $K^*$, and $\Tr(cy)=c\Tr(y)$ for $c\in K$. So the condition depends only on $k$ modulo $n$. The elements of trace $0$ form a space of dimension $2$ over $K$, with $q^2-1$ nonzero elements. Each $k\in D$ stands for $q-1$ of them, so $|D|=q+1$. Now let $u\neq0$ be a difference $k-l$ with $k,l\in D$, and $y=g^k$. Then $\Tr(y)=0$ and $\Tr(g^{-u}y)=0$. As $g^{-u}$ is not in $K$, these are two independent linear conditions. Their solutions form a space of dimension $1$, so $k$ is determined by $u$.
\end{proof}

\subsection{Few common members}

\begin{lemma}\label{few}
Let $D$ be the set of Lemma~\ref{singer}, let $m\ge2$ be a number that is not a multiple of the characteristic of $K$, and let $s\in\Z_n$.
\begin{enumerate}[nosep,label=(\roman*)]
\item If $m+1<q$, then at most $m$ members $k\in D$ have $s+mk\in D$.
\item If $2m+1<q$, then at most $2m$ members $k\in D$ have $s-mk\in D$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $c=g^s$, $c_1=c^q$, $c_2=c^{q^2}$, and let $y=g^k$ with $\Tr(y)=0$. Then $y^{q^2}=-(y+y^q)$.

(i) The condition is $\Tr(cy^m)=0$, and $\Tr(cy^m)=cy^m+c_1y^{mq}+c_2y^{mq^2}=P(y)$ with
\[P(X)=cX^m+c_1X^{mq}+(-1)^mc_2(X+X^q)^m .\]
The degree of $P$ is at most $mq$. The coefficient of $X^{q+m-1}$ is $\pm mc_2$, which is not $0$; the first two terms do not contribute, because $m\neq q+m-1\ne mq$. So $P\neq0$ has at most $mq$ roots. If $y$ is a root with trace $0$, then so is $dy$ for all $d\in K^*$, and these $q-1$ elements belong to the same $k$. If there are $N$ such $k$, then $N(q-1)\le mq<(m+1)(q-1)$, so $N\le m$.

(ii) The condition is $\Tr(cy^{-m})=0$. Multiply it by $(y\,y^q\,y^{q^2})^m\ne0$. It becomes $P(y)=0$ with
\[P(X)=(-1)^mc\,\bigl(X^q(X+X^q)\bigr)^m+(-1)^mc_1\bigl(X(X+X^q)\bigr)^m+c_2X^{(q+1)m}.\]
The degree is at most $2mq$. The coefficient of $X^{2m}$ is $\pm c_1\ne0$, because the first and the third term have only powers from $X^{(q+1)m}$ on. As before, $N(q-1)\le2mq<(2m+1)(q-1)$, so $N\le2m$.
\end{proof}

\begin{lemma}\label{empty}
Let $D$ be a difference set and $t$ coprime to $n$. For $s\in\Z_n$ let $f(s)$ be the number of $k\in D$ with $s+tk\in D$. If $f(s)\le M$ for all $s$, then the number $w$ of $s$ with $f(s)=0$ satisfies
\[q^2+q\le M(w+q).\]
\end{lemma}
\begin{proof}
Each pair $(k,l)\in D\by D$ has $l=s+tk$ for one $s$, so $\sum_sf(s)=(q+1)^2=n+q$. A pair $k\neq k'$ of members of $D$ is counted in $\sum_sf(s)(f(s)-1)$ when $s+tk$ and $s+tk'$ are both in $D$. Their difference $t(k-k')\ne0$ occurs in $D$ exactly once, so there is exactly one such $s$, and the sum is $q(q+1)$. The sum of $f(s)-1$ over the $s$ with $f(s)\ge1$ is $(n+q)-(n-w)=q+w$. For these $s$ we have $f(s)(f(s)-1)\le M(f(s)-1)$. Hence $q(q+1)\le M(q+w)$.
\end{proof}

\subsection{Sums of two members}

For $r\in\Z_n$ let $e(r)$ be the number of $k\in D$ with $r-k\in D$.

\begin{lemma}\label{reflect}
$e(r)\le2$ for all $r$, and $e(r)=1$ exactly if $r\in2D$. So $e(r)=0$ or $e(r)+[r\in2D]=2$.
\end{lemma}
\begin{proof}
If $x+x'=y+y'$ with all four in $D$, then $x-y=y'-x'$, so $x=y$ or $x=y'$. So the solutions of $x+x'=r$ are $(x,x')$ and $(x',x)$ only. They are the same if $r=2x$. As $n$ is odd, $r=2x$ for at most one $x\in D$.
\end{proof}

\begin{lemma}\label{dev}
Let $E$ be a difference set and $S\subset\Z_n$, and let $g(r)$ be the number of $s\in S$ with $s-r\in E$. Then
\[\sum_r\Bigl(g(r)-\frac{(q+1)|S|}n\Bigr)^2\le q|S|.\]
The same holds for the number of $s\in S$ with $s+r\in E$.
\end{lemma}
\begin{proof}
We have $\sum_rg(r)=(q+1)|S|$. The sum $\sum_rg(r)^2$ counts triples $(s,s',r)$ with $s-r$ and $s'-r$ in $E$. There are $q+1$ values of $r$ if $s=s'$ and exactly one if $s\ne s'$. So $\sum g^2=(q+1)|S|+|S|(|S|-1)=q|S|+|S|^2$. The left side of the claim is therefore $q|S|+|S|^2-(q+1)^2|S|^2/n$, and $(q+1)^2=n+q\ge n$. For $s+r$ replace $r$ by $-r$.
\end{proof}

\begin{lemma}\label{notsum}
Let $D$ be a difference set and $S,U\subset\Z_n$ with $W=|S||U|$. If
\begin{equation}\label{need}
4n^2(q+3)<3q(q-1)^2W,
\end{equation}
then there are $s\in S$ and $u\in U$ with $e(s+u)=0$.
\end{lemma}
\begin{proof}
Suppose not. By Lemma~\ref{reflect}, $e(s+u)+[s+u\in2D]=2$ for all pairs. Add this over all pairs: $E_1+E_2=2W$, where $E_1=\sum e(s+u)$ and $E_2$ is the number of pairs with $s+u\in2D$.

$E_1$ counts $(s,u,x,y)$ with $s+u=x+y$ and $x,y\in D$. With $r=s-x=y-u$ we get $E_1=\sum_rg(r)g'(r)$, where $g(r)$ counts the $s\in S$ with $s-r\in D$ and $g'(r)$ counts the $u\in U$ with $u+r\in D$. By Lemma~\ref{dev} and the Cauchy--Schwarz inequality,
\[E_1\le\frac{(q+1)^2W}n+q\sqrt W .\]
The set $2D$ is also a difference set. For fixed $u$ let $G(u)$ be the number of $s\in S$ with $s+u\in2D$. Then $E_2=\sum_{u\in U}G(u)$, and by Lemma~\ref{dev} and Cauchy--Schwarz, over the $|U|$ terms,
\[E_2\le\frac{(q+1)W}n+\sqrt{qW}.\]
Together, $W\bigl(2n-(q+1)(q+2)\bigr)\le n(q+\sqrt q)\sqrt W$. Here $2n-(q+1)(q+2)=q(q-1)$, so $q^2(q-1)^2W\le n^2(q+\sqrt q)^2$. As $(x+y)^2\le\frac43x^2+4y^2$ for all real $x,y$, we have $(q+\sqrt q)^2\le\frac43q(q+3)$. This gives $3q(q-1)^2W\le4n^2(q+3)$, against~\eqref{need}.
\end{proof}

\subsection{The three sets}

\begin{proof}[Proof of Theorem~\ref{main} for odd $q\ge9$ and for $q=2^k\ge32$]
Let $D$ be the set of Lemma~\ref{singer}, and $t=2$ or $5$ as above. Let $S$ be the set of all $s$ for which no $k\in D$ has $s+tk\in D$, and $U$ the set of all $u$ for which no $k\in D$ has $u-tk\in D$. Suppose there are $s\in S$ and $u\in U$ with $e(s+u)=0$, and put $r=s+u$. Then
\begin{itemize}[nosep]
\item $D$ and $tD+s$ are disjoint, because $s\in S$;
\item $D$ and $r-D$ are disjoint, because $e(r)=0$;
\item $tD+s$ and $r-D$ are disjoint: $tk+s=r-k'$ would give $k'=u-tk\in D$, against $u\in U$.
\end{itemize}
So these are three disjoint difference sets. By Lemma~\ref{notsum} it remains to prove~\eqref{need}. Lemma~\ref{few} applies with $m=t$, since $2$ is not a multiple of an odd characteristic, $5$ is not a multiple of $2$, and $2t+1<q$. Lemma~\ref{empty} then gives lower bounds for $|S|$ and $|U|$.

\emph{Odd $q\ge9$.} Here $M=2$ for $S$ and $M=4$ for $U$, so $|S|\ge\frac12q(q-1)$ and $|U|\ge\frac14q(q-3)$. It is enough that
\[32n^2(q+3)<3q^3(q-1)^3(q-3).\]
For $q\ge9$ we have $n\le\frac{91}{81}q^2$ and $q+3\le\frac43q$, so the left side is less than $54q^5$. Also $q-1\ge\frac89q$ and $q-3\ge\frac23q$, so the right side is more than $1.4\,q^7>113q^5$.

\emph{$q=2^k\ge32$.} Here $M=5$ and $M=10$, so $|S|\ge\frac15q(q-4)$ and $|U|\ge\frac1{10}q(q-9)$. It is enough that
\[200n^2(q+3)<3q^3(q-1)^2(q-4)(q-9).\]
For $q\ge32$ we have $n\le\frac{1057}{1024}q^2$ and $q+3\le\frac{35}{32}q$, so the left side is less than $234q^5$. The right side is at least $3\cdot(\frac{31}{32})^2\cdot\frac{28}{32}\cdot\frac{23}{32}\,q^7>1.7\,q^7>1740q^5$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} for the other $q$]
The prime powers $q\ge3$ that are left are $3,4,5,7,8,16$. For $q=5,7,8,16$ the appendix lists three disjoint difference sets. For $q=3$ and $q=4$ it lists three disjoint rectangle-free tables with $n(q+1)$ places, and Lemmas~\ref{bound}, \ref{tables} and~\ref{flat} finish the proof.

Let $q=2$, so $n=7$, and suppose that a box-free set has $49+3\cdot21=112$ cells. As in Lemma~\ref{bound}, with $h$ for the number of filled layers at a place, $\sum h=112$ and $\sum\cc h\le3\cdot21=63$ over the $49$ places. But $2h\le3+\cc h$ for every whole number $h\ge0$, so $224\le147+63=210$, a contradiction.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{planes}]
By Theorem~\ref{main} the bound of Lemma~\ref{bound} is attained for $a=3$, $b=c=n$ and $M=n(q+1)$. Lemma~\ref{room} gives three pairwise disjoint rectangle-free sets with $n(q+1)$ places. For each of them equality holds in the proof of Lemma~\ref{flat}, so any two columns are together in exactly one row, and every row has $q$ or $q+1$ places. The average is $q+1$, so every row has $q+1$ places. These are the incidence tables of projective planes of order $q$.
\end{proof}

\begin{question}
For $q=4$ we have three disjoint planes. Kr\v{c}adinac asked in a talk in 2025~\cite{KrT} for four, which would fill the $21\by21$ table except for one place in each row and column. What is $F(3,7,7)$? For a fixed $a\ge4$, does $F(a,n,n)=n^2+\cc an(q+1)$ hold for every large prime power $q$? By Lemma~\ref{room} this asks for $\cc a$ pairwise disjoint planes, and $\cc a\le q$ is necessary. How many translates of multiples of one Singer set can be pairwise disjoint?
\end{question}

\section{The Lean proofs}\label{sec:lean}
All theorems in this paper are proved in Lean~4~\cite{Lean} with its library Mathlib~\cite{Mathlib}. The proofs depend only on the three standard axioms of Lean (propositional extensionality, choice, and soundness of quotients). The finite checks of the examples are evaluated by Lean itself, and no external program is trusted. The files are at \url{https://github.com/capnrob97/erdos-box-projective-planes} (version~1.0.2), with a version of the proofs that names the Lean lemma for each step. The same proofs, packaged as separate theorems, are on the platform prove2.me. The main results are these, and each name is a link to the theorem there:
\begin{center}\small\begin{tabular}{ll}\toprule
Result & Lean theorem (all names start with \texttt{PlaneBox})\\\midrule
Theorem~\ref{main}, $q\ge3$ & \href{https://prove2.me/theorems/9bb82642-36cf-5ad4-98cd-24a099da51ff}{\texttt{exact\_all}}\\
Theorem~\ref{main}, $q=2$ & \href{https://prove2.me/theorems/544a3665-3ebd-530c-8f28-116afe8528aa}{\texttt{not\_two}}\\
Theorem~\ref{many} & \href{https://prove2.me/theorems/485f1a13-7b1c-5403-b493-5f0e155a1bdb}{\texttt{many\_layers}}\\
Theorem~\ref{square}, the bounds & \href{https://prove2.me/theorems/019b3648-b6e4-5039-afda-111a63945b88}{\texttt{many\_layers\_square}}\\
Theorem~\ref{square}, $a=4$ & \href{https://prove2.me/theorems/d83a6b77-1592-54c6-af6b-c9b855c69805}{\texttt{exact\_four\_57}}, \href{https://prove2.me/theorems/4168a1b8-95c9-59c3-a20e-bf0f0af93454}{\texttt{\_73}}, \href{https://prove2.me/theorems/3c18112c-31f8-51ed-a41d-1cc8934171c0}{\texttt{\_91}}, \href{https://prove2.me/theorems/b67f1fd0-ba23-57a0-bb41-d3a3222ea065}{\texttt{\_133}}, \href{https://prove2.me/theorems/19148490-6437-5671-b7c8-56aba0ab43bd}{\texttt{\_183}}\\
Theorem~\ref{square}, $a=5$ & \href{https://prove2.me/theorems/bf685fae-1434-55cb-aca7-9a0200c0d456}{\texttt{exact\_five\_183}}\\
Lemma~\ref{room}, for square tables & \href{https://prove2.me/theorems/311e9dae-c0ad-5372-a204-0cdbfe075b8f}{\texttt{exact\_iff}}\\\bottomrule
\end{tabular}\end{center}
A separate program, which does not use Lean, checks all examples of the appendix cell by cell.

Lean verifies proofs, not the meaning of definitions. The definitions take a few lines, in the file \texttt{Defs.lean}, and speak directly about finite sets of triples. Corollary~\ref{planes} is not stated in Lean; it follows from Theorem~\ref{main} with Lemma~\ref{room}, whose version for square tables is \texttt{exact\_iff}.

\section{Use of AI systems}\label{sec:ai}
AI systems did most of the technical work in this paper, and we want to say this plainly. Claude (Anthropic) proposed the question, found the proofs, wrote the Lean statements, planned the formal proofs, checked the results and drafted this text. Four local agents wrote the Lean proofs from the statements, the ideas and hints. Clyde (OpenClaw with the model Qwen4-35B-A3B) proved the main theorems. Bonnie (Hermes Agent with qwen3.6 27B) found the tables for $q=3$ and $q=4$ and the six tables for $q=7$, and proved many of the counting lemmas. Floyd (Hermes Agent with qwen3.8 27B) and Bugsy (Hermes Agent with Qwen4-35B-A3B) proved further lemmas. The author directed the work, takes full responsibility for the content, and is not a professional mathematician.

\appendix
\section{The explicit examples}
The examples are also in the file \texttt{examples.json} of the repository.

\subsection*{Pairwise disjoint difference sets}

\paragraph{$a=3$, $q=5$, $n=31$.}
\begin{enumerate}[nosep]\small\sloppy
\item $\{0,\,\allowbreak 1,\,\allowbreak 3,\,\allowbreak 8,\,\allowbreak 12,\,\allowbreak 18\}$
\item $\{2,\,\allowbreak 4,\,\allowbreak 5,\,\allowbreak 10,\,\allowbreak 22,\,\allowbreak 26\}$
\item $\{6,\,\allowbreak 7,\,\allowbreak 14,\,\allowbreak 17,\,\allowbreak 19,\,\allowbreak 23\}$
\end{enumerate}

\paragraph{$a=3$, $q=7$, $n=57$.}
\begin{enumerate}[nosep]\small\sloppy
\item $\{0,\,\allowbreak 1,\,\allowbreak 3,\,\allowbreak 13,\,\allowbreak 32,\,\allowbreak 36,\,\allowbreak 43,\,\allowbreak 52\}$
\item $\{2,\,\allowbreak 4,\,\allowbreak 8,\,\allowbreak 9,\,\allowbreak 17,\,\allowbreak 28,\,\allowbreak 31,\,\allowbreak 49\}$
\item $\{6,\,\allowbreak 16,\,\allowbreak 18,\,\allowbreak 19,\,\allowbreak 24,\,\allowbreak 33,\,\allowbreak 40,\,\allowbreak 44\}$
\end{enumerate}

\paragraph{$a=3$, $q=8$, $n=73$.}
\begin{enumerate}[nosep]\small\sloppy
\item $\{0,\,\allowbreak 1,\,\allowbreak 3,\,\allowbreak 7,\,\allowbreak 15,\,\allowbreak 31,\,\allowbreak 36,\,\allowbreak 54,\,\allowbreak 63\}$
\item $\{4,\,\allowbreak 6,\,\allowbreak 9,\,\allowbreak 13,\,\allowbreak 19,\,\allowbreak 27,\,\allowbreak 38,\,\allowbreak 39,\,\allowbreak 55\}$
\item $\{8,\,\allowbreak 16,\,\allowbreak 20,\,\allowbreak 22,\,\allowbreak 23,\,\allowbreak 33,\,\allowbreak 42,\,\allowbreak 60,\,\allowbreak 65\}$
\end{enumerate}

\paragraph{$a=3$, $q=16$, $n=273$.}
\begin{enumerate}[nosep]\small\sloppy
\item $\{23,\,\allowbreak 37,\,\allowbreak 46,\,\allowbreak 74,\,\allowbreak 91,\,\allowbreak 92,\,\allowbreak 95,\,\allowbreak 107,\,\allowbreak 117,\,\allowbreak 148,\,\allowbreak 155,\,\allowbreak 182,\,\allowbreak 184,\,\allowbreak 190,\,\allowbreak 195,\,\allowbreak 214,\,\allowbreak 234\}$
\item $\{48,\,\allowbreak 87,\,\allowbreak 100,\,\allowbreak 106,\,\allowbreak 110,\,\allowbreak 124,\,\allowbreak 140,\,\allowbreak 165,\,\allowbreak 191,\,\allowbreak 194,\,\allowbreak 196,\,\allowbreak 203,\,\allowbreak 211,\,\allowbreak 238,\,\allowbreak 239,\,\allowbreak 260,\,\allowbreak 271\}$
\item $\{10,\,\allowbreak 20,\,\allowbreak 25,\,\allowbreak 97,\,\allowbreak 115,\,\allowbreak 121,\,\allowbreak 143,\,\allowbreak 147,\,\allowbreak 164,\,\allowbreak 200,\,\allowbreak 209,\,\allowbreak 212,\,\allowbreak 223,\,\allowbreak 225,\,\allowbreak 256,\,\allowbreak 263,\,\allowbreak 264\}$
\end{enumerate}

\paragraph{$a=4$, $q=8$, $n=73$.}
\begin{enumerate}[nosep]\small\sloppy
\item $\{0,\,\allowbreak 1,\,\allowbreak 3,\,\allowbreak 7,\,\allowbreak 15,\,\allowbreak 31,\,\allowbreak 36,\,\allowbreak 54,\,\allowbreak 63\}$
\item $\{2,\,\allowbreak 5,\,\allowbreak 11,\,\allowbreak 18,\,\allowbreak 22,\,\allowbreak 23,\,\allowbreak 37,\,\allowbreak 45,\,\allowbreak 47\}$
\item $\{4,\,\allowbreak 6,\,\allowbreak 9,\,\allowbreak 13,\,\allowbreak 19,\,\allowbreak 27,\,\allowbreak 38,\,\allowbreak 39,\,\allowbreak 55\}$
\item $\{8,\,\allowbreak 17,\,\allowbreak 35,\,\allowbreak 40,\,\allowbreak 56,\,\allowbreak 64,\,\allowbreak 68,\,\allowbreak 70,\,\allowbreak 71\}$
\item $\{10,\,\allowbreak 14,\,\allowbreak 20,\,\allowbreak 21,\,\allowbreak 29,\,\allowbreak 41,\,\allowbreak 43,\,\allowbreak 46,\,\allowbreak 59\}$
\item $\{12,\,\allowbreak 25,\,\allowbreak 28,\,\allowbreak 30,\,\allowbreak 42,\,\allowbreak 50,\,\allowbreak 51,\,\allowbreak 57,\,\allowbreak 61\}$
\end{enumerate}

\paragraph{$a=4$, $q=9$, $n=91$.}
\begin{enumerate}[nosep]\small\sloppy
\item $\{0,\,\allowbreak 2,\,\allowbreak 3,\,\allowbreak 13,\,\allowbreak 17,\,\allowbreak 33,\,\allowbreak 38,\,\allowbreak 45,\,\allowbreak 67,\,\allowbreak 85\}$
\item $\{5,\,\allowbreak 9,\,\allowbreak 19,\,\allowbreak 20,\,\allowbreak 22,\,\allowbreak 28,\,\allowbreak 46,\,\allowbreak 68,\,\allowbreak 75,\,\allowbreak 80\}$
\item $\{7,\,\allowbreak 8,\,\allowbreak 12,\,\allowbreak 14,\,\allowbreak 34,\,\allowbreak 42,\,\allowbreak 51,\,\allowbreak 74,\,\allowbreak 84,\,\allowbreak 87\}$
\item $\{10,\,\allowbreak 16,\,\allowbreak 24,\,\allowbreak 26,\,\allowbreak 31,\,\allowbreak 59,\,\allowbreak 77,\,\allowbreak 78,\,\allowbreak 81,\,\allowbreak 90\}$
\item $\{18,\,\allowbreak 27,\,\allowbreak 35,\,\allowbreak 55,\,\allowbreak 57,\,\allowbreak 61,\,\allowbreak 62,\,\allowbreak 73,\,\allowbreak 76,\,\allowbreak 86\}$
\item $\{21,\,\allowbreak 32,\,\allowbreak 41,\,\allowbreak 47,\,\allowbreak 48,\,\allowbreak 66,\,\allowbreak 69,\,\allowbreak 71,\,\allowbreak 79,\,\allowbreak 83\}$
\end{enumerate}

\paragraph{$a=4$, $q=11$, $n=133$.}
\begin{enumerate}[nosep]\small\sloppy
\item $\{0,\,\allowbreak 2,\,\allowbreak 6,\,\allowbreak 27,\,\allowbreak 34,\,\allowbreak 39,\,\allowbreak 49,\,\allowbreak 57,\,\allowbreak 58,\,\allowbreak 93,\,\allowbreak 119,\,\allowbreak 122\}$
\item $\{3,\,\allowbreak 10,\,\allowbreak 11,\,\allowbreak 15,\,\allowbreak 35,\,\allowbreak 38,\,\allowbreak 78,\,\allowbreak 88,\,\allowbreak 97,\,\allowbreak 99,\,\allowbreak 114,\,\allowbreak 130\}$
\item $\{5,\,\allowbreak 40,\,\allowbreak 41,\,\allowbreak 45,\,\allowbreak 52,\,\allowbreak 55,\,\allowbreak 71,\,\allowbreak 73,\,\allowbreak 79,\,\allowbreak 96,\,\allowbreak 116,\,\allowbreak 125\}$
\item $\{7,\,\allowbreak 32,\,\allowbreak 42,\,\allowbreak 54,\,\allowbreak 80,\,\allowbreak 81,\,\allowbreak 95,\,\allowbreak 98,\,\allowbreak 100,\,\allowbreak 104,\,\allowbreak 111,\,\allowbreak 132\}$
\item $\{19,\,\allowbreak 53,\,\allowbreak 65,\,\allowbreak 68,\,\allowbreak 69,\,\allowbreak 94,\,\allowbreak 101,\,\allowbreak 107,\,\allowbreak 112,\,\allowbreak 121,\,\allowbreak 129,\,\allowbreak 131\}$
\item $\{25,\,\allowbreak 29,\,\allowbreak 43,\,\allowbreak 51,\,\allowbreak 60,\,\allowbreak 62,\,\allowbreak 63,\,\allowbreak 87,\,\allowbreak 92,\,\allowbreak 102,\,\allowbreak 108,\,\allowbreak 115\}$
\end{enumerate}

\paragraph{$a=4$, $q=13$, $n=183$.}
\begin{enumerate}[nosep]\small\sloppy
\item $\{0,\,\allowbreak 1,\,\allowbreak 11,\,\allowbreak 20,\,\allowbreak 23,\,\allowbreak 56,\,\allowbreak 60,\,\allowbreak 73,\,\allowbreak 94,\,\allowbreak 108,\,\allowbreak 137,\,\allowbreak 152,\,\allowbreak 176,\,\allowbreak 178\}$
\item $\{6,\,\allowbreak 26,\,\allowbreak 40,\,\allowbreak 84,\,\allowbreak 90,\,\allowbreak 95,\,\allowbreak 119,\,\allowbreak 121,\,\allowbreak 149,\,\allowbreak 157,\,\allowbreak 166,\,\allowbreak 167,\,\allowbreak 170,\,\allowbreak 182\}$
\item $\{8,\,\allowbreak 41,\,\allowbreak 42,\,\allowbreak 51,\,\allowbreak 72,\,\allowbreak 97,\,\allowbreak 100,\,\allowbreak 104,\,\allowbreak 112,\,\allowbreak 117,\,\allowbreak 123,\,\allowbreak 139,\,\allowbreak 141,\,\allowbreak 177\}$
\item $\{12,\,\allowbreak 16,\,\allowbreak 21,\,\allowbreak 54,\,\allowbreak 75,\,\allowbreak 78,\,\allowbreak 98,\,\allowbreak 130,\,\allowbreak 146,\,\allowbreak 148,\,\allowbreak 158,\,\allowbreak 159,\,\allowbreak 165,\,\allowbreak 173\}$
\item $\{14,\,\allowbreak 28,\,\allowbreak 48,\,\allowbreak 55,\,\allowbreak 67,\,\allowbreak 70,\,\allowbreak 71,\,\allowbreak 80,\,\allowbreak 88,\,\allowbreak 116,\,\allowbreak 118,\,\allowbreak 142,\,\allowbreak 147,\,\allowbreak 153\}$
\item $\{22,\,\allowbreak 25,\,\allowbreak 34,\,\allowbreak 44,\,\allowbreak 45,\,\allowbreak 50,\,\allowbreak 52,\,\allowbreak 76,\,\allowbreak 91,\,\allowbreak 120,\,\allowbreak 134,\,\allowbreak 155,\,\allowbreak 168,\,\allowbreak 172\}$
\end{enumerate}

\paragraph{$a=5$, $q=13$, $n=183$.}
\begin{enumerate}[nosep]\small\sloppy
\item $\{22,\,\allowbreak 28,\,\allowbreak 32,\,\allowbreak 65,\,\allowbreak 83,\,\allowbreak 100,\,\allowbreak 121,\,\allowbreak 129,\,\allowbreak 130,\,\allowbreak 132,\,\allowbreak 145,\,\allowbreak 152,\,\allowbreak 157,\,\allowbreak 171\}$
\item $\{7,\,\allowbreak 29,\,\allowbreak 63,\,\allowbreak 90,\,\allowbreak 102,\,\allowbreak 105,\,\allowbreak 109,\,\allowbreak 111,\,\allowbreak 125,\,\allowbreak 149,\,\allowbreak 154,\,\allowbreak 162,\,\allowbreak 179,\,\allowbreak 180\}$
\item $\{18,\,\allowbreak 49,\,\allowbreak 50,\,\allowbreak 54,\,\allowbreak 74,\,\allowbreak 76,\,\allowbreak 88,\,\allowbreak 91,\,\allowbreak 97,\,\allowbreak 104,\,\allowbreak 137,\,\allowbreak 148,\,\allowbreak 156,\,\allowbreak 166\}$
\item $\{3,\,\allowbreak 8,\,\allowbreak 12,\,\allowbreak 26,\,\allowbreak 27,\,\allowbreak 39,\,\allowbreak 87,\,\allowbreak 93,\,\allowbreak 95,\,\allowbreak 133,\,\allowbreak 136,\,\allowbreak 158,\,\allowbreak 165,\,\allowbreak 175\}$
\item $\{13,\,\allowbreak 20,\,\allowbreak 30,\,\allowbreak 36,\,\allowbreak 60,\,\allowbreak 69,\,\allowbreak 71,\,\allowbreak 89,\,\allowbreak 114,\,\allowbreak 117,\,\allowbreak 169,\,\allowbreak 177,\,\allowbreak 181,\,\allowbreak 182\}$
\item $\{2,\,\allowbreak 6,\,\allowbreak 9,\,\allowbreak 51,\,\allowbreak 78,\,\allowbreak 101,\,\allowbreak 106,\,\allowbreak 107,\,\allowbreak 115,\,\allowbreak 131,\,\allowbreak 141,\,\allowbreak 153,\,\allowbreak 172,\,\allowbreak 174\}$
\item $\{19,\,\allowbreak 35,\,\allowbreak 53,\,\allowbreak 55,\,\allowbreak 61,\,\allowbreak 72,\,\allowbreak 84,\,\allowbreak 85,\,\allowbreak 94,\,\allowbreak 99,\,\allowbreak 139,\,\allowbreak 142,\,\allowbreak 146,\,\allowbreak 167\}$
\item $\{1,\,\allowbreak 16,\,\allowbreak 33,\,\allowbreak 40,\,\allowbreak 58,\,\allowbreak 59,\,\allowbreak 67,\,\allowbreak 70,\,\allowbreak 80,\,\allowbreak 103,\,\allowbreak 108,\,\allowbreak 164,\,\allowbreak 168,\,\allowbreak 170\}$
\item $\{0,\,\allowbreak 4,\,\allowbreak 17,\,\allowbreak 38,\,\allowbreak 52,\,\allowbreak 81,\,\allowbreak 96,\,\allowbreak 120,\,\allowbreak 122,\,\allowbreak 127,\,\allowbreak 128,\,\allowbreak 138,\,\allowbreak 147,\,\allowbreak 150\}$
\item $\{14,\,\allowbreak 31,\,\allowbreak 43,\,\allowbreak 57,\,\allowbreak 64,\,\allowbreak 66,\,\allowbreak 79,\,\allowbreak 82,\,\allowbreak 113,\,\allowbreak 119,\,\allowbreak 123,\,\allowbreak 124,\,\allowbreak 143,\,\allowbreak 151\}$
\end{enumerate}

\subsection*{Three disjoint tables for $q=3$ and $q=4$}
Row $x$ of each table has the places in the listed columns.

\begin{samepage}\paragraph{$n=13$.}~\nopagebreak
\begin{center}\nopagebreak\small\begin{tabular}{rlll}\toprule row & first table & second table & third table\\\midrule
0 & 0, 1, 3, 9 & 2, 6, 7, 11 & 4, 5, 10, 12\\
1 & 1, 2, 4, 10 & 6, 8, 9, 12 & 3, 5, 7, 11\\
2 & 2, 3, 5, 11 & 0, 1, 4, 6 & 7, 8, 9, 10\\
3 & 3, 4, 6, 12 & 0, 7, 9, 10 & 1, 2, 5, 8\\
4 & 0, 4, 5, 7 & 1, 2, 3, 9 & 6, 8, 11, 12\\
5 & 1, 5, 6, 8 & 3, 4, 7, 12 & 0, 2, 10, 11\\
6 & 2, 6, 7, 9 & 1, 10, 11, 12 & 0, 3, 4, 8\\
7 & 3, 7, 8, 10 & 0, 2, 5, 12 & 1, 4, 9, 11\\
8 & 4, 8, 9, 11 & 3, 5, 6, 10 & 0, 1, 7, 12\\
9 & 5, 9, 10, 12 & 0, 3, 8, 11 & 2, 4, 6, 7\\
10 & 0, 6, 10, 11 & 1, 5, 7, 8 & 2, 3, 9, 12\\
11 & 1, 7, 11, 12 & 2, 4, 8, 10 & 0, 5, 6, 9\\
12 & 0, 2, 8, 12 & 4, 5, 9, 11 & 1, 3, 6, 10\\
\bottomrule\end{tabular}\end{center}\end{samepage}
\par\pagebreak[2]

\begin{samepage}\paragraph{$n=21$.}~\nopagebreak
\begin{center}\nopagebreak\small\begin{tabular}{rlll}\toprule row & first table & second table & third table\\\midrule
0 & 0, 1, 4, 14, 16 & 6, 7, 8, 12, 18 & 2, 5, 9, 15, 17\\
1 & 1, 2, 5, 15, 17 & 0, 8, 10, 11, 16 & 4, 9, 14, 18, 20\\
2 & 2, 3, 6, 16, 18 & 5, 8, 13, 17, 20 & 1, 4, 10, 11, 15\\
3 & 3, 4, 7, 17, 19 & 2, 8, 9, 14, 15 & 5, 11, 12, 16, 20\\
4 & 4, 5, 8, 18, 20 & 6, 11, 15, 17, 19 & 3, 7, 9, 10, 12\\
5 & 0, 5, 6, 9, 19 & 1, 7, 13, 15, 16 & 2, 3, 8, 11, 14\\
6 & 1, 6, 7, 10, 20 & 3, 9, 11, 13, 18 & 4, 8, 12, 17, 19\\
7 & 0, 2, 7, 8, 11 & 4, 6, 10, 13, 14 & 3, 15, 16, 18, 19\\
8 & 1, 3, 8, 9, 12 & 2, 4, 5, 7, 11 & 0, 10, 14, 16, 17\\
9 & 2, 4, 9, 10, 13 & 5, 14, 16, 18, 19 & 0, 7, 8, 15, 20\\
10 & 3, 5, 10, 11, 14 & 0, 4, 15, 18, 20 & 1, 8, 9, 13, 16\\
11 & 4, 6, 11, 12, 15 & 0, 3, 7, 14, 17 & 2, 10, 13, 19, 20\\
12 & 5, 7, 12, 13, 16 & 1, 2, 10, 17, 18 & 0, 6, 9, 11, 19\\
13 & 6, 8, 13, 14, 17 & 7, 9, 10, 19, 20 & 0, 1, 2, 12, 18\\
14 & 7, 9, 14, 15, 18 & 0, 2, 12, 13, 19 & 1, 3, 6, 17, 20\\
15 & 8, 10, 15, 16, 19 & 1, 11, 12, 14, 20 & 0, 3, 4, 5, 13\\
16 & 9, 11, 16, 17, 20 & 1, 3, 4, 8, 19 & 6, 12, 13, 14, 15\\
17 & 0, 10, 12, 17, 18 & 2, 3, 6, 16, 20 & 1, 5, 7, 14, 19\\
18 & 1, 11, 13, 18, 19 & 3, 5, 10, 12, 15 & 2, 4, 6, 7, 16\\
19 & 2, 12, 14, 19, 20 & 0, 1, 5, 6, 9 & 7, 11, 13, 17, 18\\
20 & 0, 3, 13, 15, 20 & 4, 9, 12, 16, 17 & 5, 6, 8, 10, 18\\
\bottomrule\end{tabular}\end{center}\end{samepage}
\par\pagebreak[2]

\subsection*{Six disjoint tables for $q=7$, $n=57$}
Write a row as $3u+i$ and a column as $3v+j$ with $0\le i,j\le2$ and $0\le u,v\le18$. The place is in the table exactly if $v-u$ modulo $19$ is in the set $B_{ij}$ listed here.

\begin{center}\small Table 1: \begin{tabular}{lll}$B_{00}=\{9\}$ & $B_{01}=\{1,7,11\}$ & $B_{02}=\{7,8,10,15\}$\\$B_{10}=\{4,15,16,18\}$ & $B_{11}=\{9\}$ & $B_{12}=\{1,7,11\}$\\$B_{20}=\{1,7,11\}$ & $B_{21}=\{7,8,10,15\}$ & $B_{22}=\{1\}$\end{tabular}\end{center}

\begin{center}\small Table 2: \begin{tabular}{lll}$B_{00}=\{2\}$ & $B_{01}=\{2,13,14\}$ & $B_{02}=\{0,3,13,17\}$\\$B_{10}=\{0,3,13,17\}$ & $B_{11}=\{8\}$ & $B_{12}=\{2,3,10\}$\\$B_{20}=\{3,14,15\}$ & $B_{21}=\{2,12,16,18\}$ & $B_{22}=\{9\}$\end{tabular}\end{center}

\begin{center}\small Table 3: \begin{tabular}{lll}$B_{00}=\{13,16,18\}$ & $B_{01}=\{10\}$ & $B_{02}=\{5,6,14,18\}$\\$B_{10}=\{1,5,11,12\}$ & $B_{11}=\{10,13,15\}$ & $B_{12}=\{15\}$\\$B_{20}=\{13\}$ & $B_{21}=\{0,1,9,13\}$ & $B_{22}=\{7,10,12\}$\end{tabular}\end{center}

\begin{center}\small Table 4: \begin{tabular}{lll}$B_{00}=\{1,3,4,15\}$ & $B_{01}=\{0,6,15\}$ & $B_{02}=\{11\}$\\$B_{10}=\{10\}$ & $B_{11}=\{0,11,16,18\}$ & $B_{12}=\{0,9,13\}$\\$B_{20}=\{0,4,10\}$ & $B_{21}=\{17\}$ & $B_{22}=\{2,4,5,16\}$\end{tabular}\end{center}

\begin{center}\small Table 5: \begin{tabular}{lll}$B_{00}=\{12,14,17\}$ & $B_{01}=\{5,9,17,18\}$ & $B_{02}=\{16\}$\\$B_{10}=\{8\}$ & $B_{11}=\{2,4,7\}$ & $B_{12}=\{4,8,16,17\}$\\$B_{20}=\{5,6,12,16\}$ & $B_{21}=\{14\}$ & $B_{22}=\{0,3,17\}$\end{tabular}\end{center}

\begin{center}\small Table 6: \begin{tabular}{lll}$B_{00}=\{0,6,10\}$ & $B_{01}=\{3\}$ & $B_{02}=\{1,2,4,9\}$\\$B_{10}=\{6,7,9,14\}$ & $B_{11}=\{1,5,14\}$ & $B_{12}=\{14\}$\\$B_{20}=\{2\}$ & $B_{21}=\{3,4,6,11\}$ & $B_{22}=\{8,14,18\}$\end{tabular}\end{center}

\end{document}